\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=2.7cm]{geometry}
\usepackage{amssymb,mathtools,microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdfauthor={Ren Hu},pdftitle={Harmonic representations and ball rigidity for Clifford Szegő kernels}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\D}{\mathcal D}
\newcommand{\E}{\mathcal E}
\newcommand{\Om}{\Omega}
\newcommand{\Si}{\Sigma}
\newcommand{\dS}{\,dS}
\newcommand{\End}{\operatorname{End}}
\newcommand{\tr}{\operatorname{tr}}
\renewcommand{\Re}{\operatorname{Re}}
\newcommand{\Cl}{\mathrm{Cl}_{0,n}}
\newcommand{\Sc}{\operatorname{Sc}}
\newcommand{\Pl}{P_{\ell}}
\newcommand{\Prt}{P_r}
\newcommand{\El}{\mathcal E_{\ell}}
\newcommand{\Er}{\mathcal E_r}
\newcommand{\nt}{\mathcal N}
\newcommand{\clo}{\overline{\Om}}
\newcommand{\Sz}{Szeg\H{o}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ball}{B(a,R)}

\title[Harmonic representations and ball rigidity]{Harmonic representations and ball rigidity\\ for Clifford Szeg\H{o} kernels}
\author[Ren Hu]{Ren Hu}
\address[Ren Hu]{School of Computing and Information Technology,
  Great Bay University, University Road No. 16, Dongguan 523000, China}
\address[Ren Hu]{Tsinghua Shenzhen International Graduate School,
  Tsinghua University, Xili University Town, Nanshan District,
  Shenzhen 518055, Guangdong, China}
\email{\href{mailto:renhu@gbu.edu.cn}{renhu@gbu.edu.cn}}
\date{30 December 2026}

\begin{document}
\begin{abstract}
We study harmonic extensions of Clifford-valued boundary data obtained by multiplying the outputs of two monogenic Hardy projections. The boundary decomposition prescribes the traces of the multipliers through the \Sz{} and Garabedian kernels at a fixed interior pole. On a bounded connected smooth domain in dimension at least three, a single multiplier making the first summand harmonic for every smooth datum exists precisely on a ball centred at the pole. In the plane the corresponding condition is connectedness of the boundary. A first-order reproducing identity on interior surfaces also gives ball rigidity when a single column of the inverse \Sz{} kernel is harmonic and grows at most polynomially near the boundary. The main results have been formalized in Lean~4.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

The Dirichlet problem on a ball admits a useful description in terms of two Hardy projections. One projection produces a left monogenic field. The other produces a right monogenic field which, after multiplication by a linear factor and conjugation, supplies the rest of the harmonic extension. Bernstein and Lanzani \cite[Theorem~5.1]{BL} obtained this formula as a higher-dimensional counterpart of Bell's planar representation. On a general smooth domain the outward normal need no longer be the trace of a linear field. How much of the formula survives this change of geometry?

Bernstein and Lanzani \cite[p.~623, (5.7)]{BL} proposed a boundary decomposition using the \Sz{} and Garabedian kernels at an interior pole. They asked when division by these kernels is possible and when the resulting terms are harmonic. A related question in their introduction concerns invertibility of the \Sz{} kernel with monogenic inverse \cite[p.~614]{BL}. The distinction between a construction near the boundary and one valid throughout the domain also arises in the work of F.~Brackx and De Schepper \cite[\S9, Remark~9.4]{BDS}. For half Dirichlet problems, Delanghe and Qian \cite[\S4]{DQ} obtained a sphere or hyperplane condition from a relation between the normals at pairs of boundary points.

The boundary decomposition determines the traces of the two multipliers. It leaves open how to extend them into the domain. We fix the pole and seek multipliers with the prescribed inverse traces that work for every boundary datum. This formulation allows us to ask how much information about the domain is already contained in the first projection. In dimension at least three, harmonicity of its product with a single such multiplier for every smooth datum characterizes balls centred at the pole. The choice of extension matters even on a ball.

The proof uses a first-order reproducing identity to turn harmonicity into equality in a diagonal estimate for the \Sz{} kernel. After the preliminaries, Section~\ref{sec:main} develops this argument for kernels invertible up to the boundary. Sections~\ref{sec:fixed} and~\ref{sec:boundary} relate it to the multipliers and to orthogonality in the original boundary norm. When an inverse may be singular at the boundary, we recover the needed identity by integrating over interior surfaces in Section~\ref{sec:moderate}. Section~\ref{sec:poles} examines invertibility and the choice of pole.

\section{Preliminaries}\label{sec:prelim}

\subsection{Clifford analysis and Hardy traces}

Let $d=n+1\ge2$ and let $\Om\subset\R^d$ be a bounded connected domain with $C^\infty$ boundary $\Si$. We fix a pole $a\in\Om$. Write $\nu$ for the outward unit normal and $dS$ for unweighted surface measure on the entire boundary, including the boundaries of holes. Put $M=|\Si|$ and $\sigma=|\mathbb S^{d-1}|$.

We work in the real Clifford algebra $\Cl$. Write $e_0=1$ and $e_i e_j+e_j e_i=-2\delta_{ij}$ for $1\le i,j\le n$. We identify $x=(x_0,\ldots,x_n)$ with the paravector $\sum_{j=0}^n x_j e_j$. Clifford conjugation reverses products and sends $e_j$ to $-e_j$ for $j>0$. For a paravector $x$ we have $x\overline x=|x|^2$. On the full algebra we use the Euclidean norm of the coefficients in the standard blade basis and the real inner product
\[
            \ip{f}{g}=\Sc\int_\Si\overline f\,g\dS .
\]
Here $\Sc$ extracts the scalar coefficient. Left and right multiplication by a fixed element have adjoints given by multiplication on the same side by its conjugate. Invertibility means two-sided invertibility in the algebra. Equivalently, the real matrix of left multiplication is nonsingular. A one-sided inverse suffices in this finite-dimensional algebra.

For $\partial_j=\partial/\partial x_j$ write
\[
          Df=\sum_{j=0}^n e_j\partial_j f,\qquad
          fD=\sum_{j=0}^n(\partial_j f)e_j .
\]
A field is left or right monogenic if the respective expression vanishes. The conjugate operators factor the full Laplacian $\Delta=\sum_{j=0}^n\partial_j^2$. Harmonicity will always be understood componentwise.

We use local smooth defining functions, with the sign chosen negative in $\Om$. When a global defining function $\rho$ is needed, we choose it to agree with signed distance near $\Si$, so that $\nabla\rho=\nu$ on $\Si$. Smooth boundary data admit smooth local extensions, hence also a global smooth representative by a partition of unity. Derivatives on $\clo$ are taken from the domain.

For a fixed aperture $\alpha>1$ put
\[
 \delta(x)=\operatorname{dist}(x,\Si),\qquad
 \Gamma_\alpha(p)=\{x\in\Om: |x-p|<\alpha\delta(x)\},\qquad
 \nt u(p)=\sup_{x\in\Gamma_\alpha(p)}|u(x)|.
\]
We suppress the dependence of constants on $\alpha$. We write $u^+$ for the interior nontangential trace. Let $H_\ell^2,H_r^2$ be the closed spaces of traces of left and right monogenic fields with $\nt u\in L^2$. The Hardy trace and Cauchy jump theorems on smooth surfaces \cite{BL,HMMPT} identify these spaces with the closures of the smooth monogenic traces. The Cauchy extensions recover the original fields and map the trace spaces continuously into $C^k$ on each compact subset of $\Om$ for every $k$. We use the $L^2$ nontangential maximal estimates for these extensions and uniqueness in the $L^2$ Dirichlet class, component by component.

Denote the orthogonal projections of $L^2(\Si;\Cl)$ onto $H_\ell^2$ and $H_r^2$ by $\Pl$ and $\Prt$. We write $\El$ and $\Er$ for the corresponding extensions from the trace spaces into $\Om$. To distinguish the orthogonal projections from the Cauchy projections, set
\[
 E(z)=\frac{\overline z}{\sigma |z|^d},\qquad E_a(y)=E(y-a).
\]
The interior Cauchy kernels are $E(y-x)\nu(y)$ on the left and $\nu(y)E(y-x)$ on the right. Write $C_\ell,C_r$ for the interior boundary projections. For smooth $u$ and $p\in\Si$ the left boundary value is
\[
 C_\ell u(p)=\tfrac12 u(p)+
 \lim_{\epsilon\downarrow0}\int_{\Si\setminus\overline{B(p,\epsilon)}}
 E(y-p)\nu(y)u(y)\dS_y .
\]
Indeed, subtracting $u(p)$ from the density leaves an absolutely integrable kernel of size $O(|y-p|^{2-d})$. For the constant density, the nonscalar terms are radial multiples of $(y-p)_i\nu_j(y)-(y-p)_j\nu_i(y)$. Their integrals vanish on every radial truncation. Indeed, the vector field
\[
 y\longmapsto w(|y-p|^2)\big((y-p)_i\,\mathbf e_j-(y-p)_j\,\mathbf e_i\big)
\]
has zero divergence for smooth $w$, where $\mathbf e_i$ are coordinate vectors. Approximate the truncated radial weight by smooth weights vanishing near the origin and apply the divergence theorem. The scalar normal flux contributes half the unit mass in the principal value. The interior Cauchy integral of the constant is the constant itself, which fixes the sign of the remaining half. The right formula follows with the factors in the indicated order. For $L^2$ data the principal values exist almost everywhere and the truncated operators converge in $L^2$ \cite{BL,HMMPT}.

Define the real isometry
\[
             Jv=\overline v\,\overline\nu,\qquad
             J^{-1}w=\overline\nu\,\overline w.
\]
Taking adjoints of the principal value kernel and using oddness of $E$ gives
$C_\ell^*=J^{-1}(I-C_r)J$. Indeed, off the diagonal the kernel on the left is $\overline{\nu(x)}\,\overline{E(x-y)}$, and the half jumps agree. Taking kernels and then orthogonal projections gives
\begin{equation}\label{eq:orth}
            (H_\ell^2)^\perp=J^{-1}H_r^2,\qquad
            I-\Pl=J^{-1}\Prt J .
\end{equation}

\subsection{The two kernels and the diagonal estimate}

Write $F=S_a$ for the left \Sz{} kernel and $L=L_a$ for the right Garabedian kernel. We normalize the latter by prescribing its Cauchy singularity at $a$. Explicitly, we set
\begin{equation}\label{eq:kernels}
 q_a=\overline{E_a\nu},\qquad F=\El\Pl q_a,\qquad
 R_a=\Er\Prt E_a,\qquad L(x)=E(x-a)-R_a(x).
\end{equation}
Thus $L$ is right monogenic away from $a$, and its regular remainder belongs to the right Hardy space on the entire domain. We identify a field with its trace when the argument lies on $\Si$. Since $Jq_a=E_a$, equation~\eqref{eq:orth} gives
\begin{equation}\label{eq:traceL}
                    L=JF=\overline F\,\overline\nu\quad\text{on }\Si .
\end{equation}
For a left Hardy field $h$ the Cauchy formula and right multiplication by constant Clifford elements give the algebra-valued identity
\begin{equation}\label{eq:cliffrepr}
                      \int_\Si\overline F h\dS=h(a).
\end{equation}
Indeed $\Pl$ commutes with right multiplication by constants, since the subspace is invariant under these maps and their adjoints. Testing against $Fc$ therefore recovers the scalar product of $h(a)$ with any constant $c$.

For pointwise boundary identities we use the smooth representatives given by the following lemma.

\begin{lemma}\label{lem:smooth}
The fields $F$ and $R_a$ extend smoothly to $\clo$. The projections $\Pl,\Prt$ preserve smooth boundary functions.
\end{lemma}
\begin{proof}
Write $K=C_\ell^*-C_\ell$. Since $C_\ell\Pl=\Pl$ and $\Pl C_\ell=C_\ell$,
\begin{equation}\label{eq:KS}
                   (I+K)\Pl=C_\ell^* .
\end{equation}
The off-diagonal kernel of $K$ is
\[
 -\frac{\overline{\nu(x)}(y-x)+\overline{y-x}\,\nu(y)}
             {\sigma |x-y|^d}.
\]
The numerator is the sum of $2\ip{\nu(x)}{y-x}$ and
$\overline{y-x}(\nu(y)-\nu(x))$, hence vanishes to second order along the diagonal. In a smooth chart use the base variable $u$ and the difference $z$. After localization, derivatives of the kernel of orders $\alpha$ in $u$ and $\beta$ in $z$ are bounded by $C_{\alpha\beta}|z|^{1-n-|\beta|}$. On $|z|\simeq2^{-j}$ the Fourier transform in $z$, differentiated $\beta$ times in frequency, is bounded with all base derivatives by
$C_{\alpha\beta N}2^{-j(1+|\beta|)}(1+2^{-j}|\xi|)^{-N}$. Summation gives symbol estimates of order $-1$. Thus $K$ gains one Sobolev derivative and is compact on $L^2$. On continuous functions compactness follows by cutting away a diagonal strip of width $\epsilon$, whose operator norm is $O(\epsilon)$.

The Cauchy projection and its adjoint preserve smooth functions by the smooth-surface singular integral calculus. Since $K^*=-K$, $I+K$ is bounded below with dense closed range in $L^2$. Iteration in \eqref{eq:KS} proves the smoothness assertion for $\Pl$, and \eqref{eq:orth} gives it for $\Prt$. Harmonic boundary regularity proves the claim for the extensions. We will also use $(I+K)F=q_a$, which follows from $C_\ell^*q_a=q_a$ by Cauchy reproduction. Compactness on $C(\Si;\Cl)$, using injectivity on $L^2$, gives a bounded inverse of $I+K$ there.
\end{proof}

To apply reproduction to a single column, we realize the algebra by real matrices. Take positive Clifford generators $\gamma_0,\ldots,\gamma_n$ with
$\gamma_i\gamma_j+\gamma_j\gamma_i=2\delta_{ij}I$. The identification
$e_j=\gamma_0\gamma_j$ for $j>0$ maps $\Cl$ onto the even subalgebra. Let $S$ be the real regular module of the positive algebra with its orthonormal blade basis. The $\gamma_j$ are symmetric, and Clifford conjugation on the even subalgebra becomes the matrix adjoint. Put
\[
 \gamma(v)=\sum_{j=0}^n v_j\gamma_j,\qquad
 \D=\sum_{j=0}^n\gamma_j\partial_j=\gamma_0 D,\qquad X=\gamma(x-a).
\]
The positive Dirac kernel is $\E(z)=\gamma(z)/(\sigma|z|^d)$. In these coordinates the original right equation $GD=0$ reads $\sum_j G_j\gamma_0\gamma_j=0$, where $G_j=\partial_jG$. We use
\begin{equation}\label{eq:sandwich}
      \D^2=\Delta,\qquad \sum_{i=0}^n\gamma_i\gamma_j\gamma_i=(2-d)\gamma_j .
\end{equation}
Both the even subspace and its right translate by $\gamma_0$ obey the same reproducing formula, since $\D$ is a left operator. Consequently \eqref{eq:cliffrepr} gives
\begin{equation}\label{eq:repro}
          \int_\Si F^*f\dS=f(a)\qquad(\D f=0)
\end{equation}
for Hardy columns in $S$, and hence for matrices by columns. This also passes to complexifications and their invariant Clifford summands by orthogonal projection. In formulas with matrices a scalar denotes the corresponding multiple of $I$.
Testing \eqref{eq:repro} with $f=1$ and $f=F$ gives
\begin{equation}\label{eq:basic}
\int_\Si F\dS=1,\qquad \int_\Si F^*F\dS=F(a)=F(a)^*,
\end{equation}
and therefore the diagonal identity of M.~Brackx \cite[Proposition~2.2, (2.5)]{Brackx},
\begin{equation}\label{eq:lower}
\int_\Si\bigl(F-M^{-1}\bigr)^*\bigl(F-M^{-1}\bigr)\dS=F(a)-M^{-1}\ge0 .
\end{equation}
In particular $F(a)$ is positive definite. By real analyticity of $F$ and connectedness of $\Om$, polynomial identities between $F$ and its derivatives which hold on a nonempty open subset hold in all of $\Om$, and by Lemma~\ref{lem:smooth} also on $\Si$.

\section{Harmonic representations and ball rigidity}\label{sec:main}

Fix $\varphi\in L^2(\Si;\Cl)$. The two projected fields that enter the representation are
\begin{equation}\label{eq:numerators}
 h_\varphi=\El\Pl(F\varphi),\qquad
 k_\varphi=\Er\Prt(\overline\varphi L).
\end{equation}
By \eqref{eq:traceL} the boundary traces of $F$ and $L$ are invertible at exactly the same points. At such points $L^{-1}=\nu\overline{F^{-1}}$. Apply \eqref{eq:orth} to $F\varphi$ and use $J(F\varphi)=\overline\varphi L$. Left multiplication by $F^{-1}$ gives the boundary decomposition of Bernstein and Lanzani \cite[(5.7)]{BL},
\begin{equation}\label{eq:BL}
 \varphi=T_a\varphi+\widetilde T_a\varphi,\qquad
 T_a\varphi=F^{-1}\Pl(F\varphi),\qquad
 \widetilde T_a\varphi=\overline{\Prt(\overline\varphi L)L^{-1}} .
\end{equation}
Indeed $F^{-1}J^{-1}w=F^{-1}\overline\nu\,\overline w=\overline{wL^{-1}}$ on the boundary. Even when both boundary inverses exist almost everywhere, division may destroy square integrability.

Equation~\eqref{eq:BL} prescribes boundary values. To specify an interior representation, we require fixed functions $A,B$ on $\Om$, independent of $\varphi$, with nontangential traces $A^+=F^{-1}$ and $B^+=L^{-1}$ almost everywhere. We ask when
\begin{equation}\label{eq:fixed}
                A h_\varphi+\overline{k_\varphi B}
\end{equation}
is harmonic. We impose no a priori regularity on $A$ and $B$ beyond the trace requirements. Section~\ref{sec:fixed} also examines the particular choice of the pointwise inverses of the interior kernels.

\begin{theorem}[Harmonic representations and rigidity]\label{thm:main}
Suppose $d\ge3$. For the pair $(\Om,a)$ the following assertions are equivalent. In each assertion involving a boundary inverse we require that inverse to exist almost everywhere. All smooth data below range over $C^\infty(\Si;\Cl)$.
\begin{enumerate}
\item[\rm (i)] $\Om=B(a,R)$ for some $R>0$.
\item[\rm (ii)] There exists $A$ with trace $F^{-1}$ such that $A h_\varphi$ is harmonic in $\Om$ for every smooth datum.
\item[\rm (iii)] There exist $A,B$ with the prescribed inverse traces such that \eqref{eq:fixed} is harmonic in $\Om$ for every smooth datum.
\item[\rm (iv)] $F$ is invertible on $\clo$ and $F^{-1}$ is harmonic on some nonempty open subset of $\Om$.
\item[\rm (v)] $F$ is invertible in $\Om$, $F^{-1}$ is harmonic in $\Om$, and $T_a\varphi\in L^2(\Si)$ for every smooth datum.
\item[\rm (vi)] For every smooth datum both terms in \eqref{eq:BL} belong to $L^2(\Si)$ and are orthogonal in the original real $L^2$ inner product.
\end{enumerate}
In \textup{(iii)} one may require harmonicity of each term separately. In \textup{(ii)}, \textup{(iii)}, \textup{(v)} and \textup{(vi)} one may replace smooth data by all $L^2$ data. Either the left or the right monogenic inverse equation may replace harmonicity of the inverse in \textup{(iv)} and \textup{(v)}.
\end{theorem}

When \textup{(iii)} holds, the sum is the unique solution of the $L^2$ Dirichlet problem. The multipliers are $A=M$ and $B(x)=M(x-a)/R$. Thus in dimension $d\ge3$ the existence of an admissible pole characterizes balls, and the pole is unique.

We first prove the equivalence of \textup{(i)} and \textup{(iv)}. Section~\ref{sec:fixed} establishes the implications
$\textup{(i)}\Rightarrow\textup{(iii)}\Rightarrow\textup{(ii)}\Rightarrow\textup{(iv)}$.
Section~\ref{sec:boundary} proves the orthogonality criterion \textup{(vi)} and treats the plane separately. The boundary integrability in \textup{(v)} allows us to dispense with invertibility on the boundary in Section~\ref{sec:moderate}, where we complete the proof.

\subsection{A first-order reproducing identity}\label{sec:identity}

The adjoint in \eqref{eq:repro} can be transferred to a differential expression in a harmonic test function. The resulting identity keeps the order of multiplication needed for inversion.

\begin{theorem}\label{thm:identity}
For $d\ge2$ and every harmonic column or matrix field $U\in C^2(\clo)$,
\begin{equation}\label{eq:identity}
(d-2)\,U(a)=\int_\Si\bigl[(d-2)\,FU+X\,\D(FU)\bigr]\dS .
\end{equation}
If $d>2$ and $\D(FU)=0$, then $\int_\Si FU\dS=U(a)$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:identity}]
Let $v\in C^2(\clo)$ be real-valued and harmonic in $\Om$. Put
\[
f=(d-2)v+(\D v)X,\qquad \D v=\sum_j\gamma_jv_j .
\]
By \eqref{eq:sandwich} and $\D(\D v)=\Delta v=0$,
\[
\D f=(d-2)\D v+(\Delta v)X+\sum_{i}\gamma_i(\D v)\gamma_i=(d-2)\D v-(d-2)\D v=0 .
\]
Since $f(a)=(d-2)v(a)$ and $f^*=(d-2)v+X\D v$, taking adjoints in \eqref{eq:repro} gives
\[
(d-2)v(a)=\int_\Si f^*F\dS=\int_\Si\bigl[(d-2)vF+X(\D v)F\bigr]\dS=\int_\Si\bigl[(d-2)Fv+X\D(Fv)\bigr]\dS ,
\]
where the last equality uses $\D F=0$. Applying the scalar identity to the entries of $U$ and multiplying on the right by constant columns or matrices proves \eqref{eq:identity}.
\end{proof}

For $d>2$ the product formula requires no condition on the Dirac derivative of $U$ alone. In the plane the coefficient $d-2$ vanishes, so the identity gives no such conclusion. Section~\ref{sec:moderate} treats fields without classical boundary values.

\subsection{Constant columns and harmonic inverses}\label{sec:closed}

Equality in the diagonal estimate \eqref{eq:lower} along a single nonzero vector forces a column of $F$ to be constant. We show that this already determines the domain. The argument is related to the characterization of spheres by single-layer potentials due to Shahgholian \cite{Shahgholian}. See also Cupini and Lanconelli \cite[Theorem~1.6 and (1.18)]{CL} and their discussion of Fichera's work. In our setting the test fields give an identity for the \emph{gradient} of the potential. Integration would leave a separate additive constant on each component of the complement. We recover the potential only along an exterior ray and obtain a second estimate from the regular part of the Garabedian kernel.

\begin{lemma}\label{lem:column}
Let $d\ge2$. If $Fq$ is constant for some $q\in S\setminus\{0\}$, then $\Om$ is a ball centred at $a$. If $\Om$ is a ball centred at $a$, then $F=M^{-1}$.
\end{lemma}

\begin{proof}
At the centre of a ball the mean value property and uniqueness of the reproducing kernel give $F=M^{-1}$. For the converse direction, let $w=Fq$. Testing \eqref{eq:repro} with constants gives $Mw=q$, so that
\begin{equation}\label{eq:mean}
q^*\Bigl(\int_\Si f\dS-Mf(a)\Bigr)=0
\end{equation}
for every monogenic $f\in C^\infty(\clo;S)$. Translate $a$ to zero. For $z\notin\clo$ test \eqref{eq:mean} with $\gamma(z-y)u/|z-y|^d$, where $u\in S$ is arbitrary. As $\gamma(v)$ is invertible for every nonzero vector $v$, we obtain
\begin{equation}\label{eq:vector-mean}
 \int_\Si\frac{z-y}{|z-y|^d}\dS_y=M\frac{z}{|z|^d}.
\end{equation}

Choose $p\in\Si$ with $|p|=R=\max_{\clo}|x|$. Then $\nu(p)=p/R$. Along $z=tp$, $t>1$, equation~\eqref{eq:vector-mean} implies
\[
 \int_\Si |z-y|^{2-d}\dS_y=M|z|^{2-d}.
\]
For $d>2$ differentiate the difference in $t$ and use its limit at infinity. For $d=2$ the equality is immediate. Since $|tp-y|\ge |p-y|$ and $|p-y|^{2-d}$ is locally integrable on $\Si$, the identity passes to $t=1$.

Taking the normal component of \eqref{eq:vector-mean} along the same ray and subtracting the zero exterior flux gives
\[
 \int_\Si\frac{(\nu(p)-\nu(y))\cdot(tp-y)}{|tp-y|^d}\dS_y
   =\frac{M}{(tR)^{d-1}} .
\]
The integrand is bounded by $C|p-y|^{2-d}$. Passing to the limit and using
$\int_\Si \nu(y)\cdot(p-y)|p-y|^{-d}\dS_y=-\sigma/2$
from the scalar half jump, we find
\[
 \frac{M}{R^{d-1}}-\frac{\sigma}{2}
 =\int_\Si\frac{\nu(p)\cdot(p-y)}{|p-y|^d}\dS_y
 \ge \frac{1}{2R}\int_\Si |p-y|^{2-d}\dS_y
 =\frac{M}{2R^{d-1}}.
\]
Here $2p\cdot(p-y)=|p-y|^2+R^2-|y|^2$. In particular $M\ge\sigma R^{d-1}$.

For the reverse bound put $N(y)=\gamma(\nu(y))$ and use the regular part of the right kernel. The field
\[
 V=-\sigma(R_a\gamma_0)^*
\]
is smooth on $\clo$ and left monogenic, since $(R_a\gamma_0)\D=0$. Equations~\eqref{eq:kernels} and~\eqref{eq:traceL} give
\[
 V(y)=\sigma N(y)F(y)-\frac{\gamma(y)}{|y|^d},\qquad y\in\Si .
\]
The product $\gamma(x)V(x)$ is harmonic, since its Laplacian is $2\D V$. Thus
\[
 u(x)=\frac{M}{|q|^2}\ip{q}{\gamma(x)V(x)q}
\]
is real harmonic and $u(0)=0$. The symmetric part of $\gamma(y)N(y)$ is $(y\cdot\nu(y))I$. Using $MF(y)q=q$ we obtain on every boundary component
\[
 u(y)=\sigma y\cdot\nu(y)-M|y|^{2-d}
       \le \sigma R-MR^{2-d}.
\]
The maximum principle gives $M\le\sigma R^{d-1}$. Equality now holds in the chord estimate, so
\[
 \int_\Si\frac{R^2-|y|^2}{|p-y|^d}\dS_y=0.
\]
The nonnegative integrand and full support of surface measure imply $|y|=R$ on all of $\Si$. Since $\Om$ lies in $B(0,R)$ and has no boundary there, it is the entire ball. This argument requires no comparison of potential constants in different holes.
\end{proof}

For an inverse smooth up to the boundary, the product in \eqref{eq:identity} is constant. The identity then gives equality in \eqref{eq:lower}.

\begin{theorem}\label{thm:closed}
For $d\ge3$, assertions \textup{(i)} and \textup{(iv)} of Theorem~\ref{thm:main} are equivalent.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:column}, on a ball with pole at its centre $F=M^{-1}$. Conversely, let $G=F^{-1}$ on $\clo$. The inverse is smooth on $\clo$ and real analytic in $\Om$, so $\Delta G=0$ on a nonempty open subset implies $\Delta G=0$ in $\Om$. Substitution of $U=G$ into \eqref{eq:identity} gives
\[
        (d-2)G(a)=(d-2)\int_\Si FG\dS=(d-2)M I .
\]
Thus $F(a)=M^{-1}I$. Equality in \eqref{eq:lower} forces $F=M^{-1}I$ on $\Si$ and throughout $\Om$. Lemma~\ref{lem:column} gives the claimed ball.
\end{proof}

The argument uses the inverse equation only through harmonicity. In particular it applies to either choice of monogenic inverse. The factor $d-2$ explains why this proof imposes no rigidity in the plane.

\section{Fixed multipliers and interior inverses}\label{sec:fixed}

\subsection{Rigidity of fixed multipliers}

Assume that $F$ is invertible almost everywhere on $\Si$. The trace of $L$ then has the same property. We do not assume either boundary inverse is bounded. Although the same datum determines both fields in \eqref{eq:numerators}, we can approximate the two fields independently.

\begin{lemma}\label{lem:dense}
The pairs $(h_\varphi,k_\varphi)$ obtained from smooth data are dense in the product of the two Hardy spaces, in their trace norms. The approximations converge with all derivatives on compact subsets of $\Om$.
\end{lemma}
\begin{proof}
Boundary multiplication by $F$ is bounded. Its adjoint is multiplication by $\overline F$, which is injective by almost everywhere invertibility. Hence the image of the smooth data is dense in $L^2$. By \eqref{eq:orth} the map
\[
        u\longmapsto(\Pl u,\Prt Ju)
\]
is an orthogonal isomorphism of real Hilbert spaces onto $H_\ell^2\oplus H_r^2$, with inverse $(p,q)\mapsto p+J^{-1}q$. Use $J(F\varphi)=\overline\varphi L$ and the interior estimates for the two extensions.
\end{proof}

\begin{lemma}\label{lem:split}
If $Ah_\varphi$ is harmonic for every smooth datum, then $A$ is smooth inside $\Om$ and $Ah$ is harmonic for every left Hardy field $h$. If only the sum \eqref{eq:fixed} is assumed harmonic for every smooth datum, both $A$ and $B$ are smooth inside $\Om$, and $Ah$ and $kB$ are separately harmonic for every left and right Hardy field $h,k$, respectively.
\end{lemma}
\begin{proof}
For the single product, approximate $1$ by the first inputs in Lemma~\ref{lem:dense}. Near any given interior point one such input is invertible. There $A=(Ah_\varphi)h_\varphi^{-1}$ is smooth. Approximation of an arbitrary $h$ now passes harmonicity to the limit.

For the sum, choose two smooth data whose pairs $(h_i,k_i)$ approximate $(1,0)$ and $(0,1)$ on a small closed interior ball. On that ball the real linear maps
\[
       (u,v)\longmapsto
       \big(u h_1+v\overline{k_1},\,u h_2+v\overline{k_2}\big)
\]
are uniformly close to the identity. Their inverses are smooth for sufficiently good approximations. Applying them to the two harmonic sums proves local smoothness of $(A,\overline B)$. Approximate $(h,0)$ and $(0,k)$ and pass to the limit in $C^2$ locally. Conjugation commutes with $\Delta$.
\end{proof}

The preceding lemmas allow us to test the multipliers on constant and linear monogenic polynomials. These tests determine all the differential constraints.

\begin{proposition}\label{prop:affine}
For a smooth multiplier $A$, harmonicity of $Ah$ for every left Hardy field is equivalent to
\begin{equation}\label{eq:leftmult}
        \Delta A=0,\qquad \partial_j A=(\partial_0 A)e_j
                    \quad(1\le j\le n).
\end{equation}
For a smooth multiplier $B$, the corresponding conditions for $kB$ are
\begin{equation}\label{eq:rightmult}
        \Delta B=0,\qquad \partial_j B=e_j(\partial_0 B)
                    \quad(1\le j\le n).
\end{equation}
If $d>2$, these conditions give precisely $A=b+cx$ and $B=p+xq$ with constant Clifford coefficients.
\end{proposition}
\begin{proof}
The constant test gives harmonicity. Apply the Laplace product rule to the polynomials $x_j-x_0e_j$, which are monogenic on both sides. This gives the first-order equations. Conversely, \eqref{eq:leftmult} gives $\Delta(Ah)=2(\partial_0 A)Dh$, and \eqref{eq:rightmult} gives $\Delta(kB)=2(kD)(\partial_0 B)$. In either system $\partial_j^2=-\partial_0^2$ on the multiplier for $j>0$. Harmonicity gives $(2-d)\partial_0^2=0$ on it. If $d>2$, the gradient of its $x_0$-derivative vanishes, and the first-order equations give the claimed affine forms by connectedness.
\end{proof}

We now use the prescribed boundary traces to identify the multipliers.

\begin{proof}[Proof of \textup{(iii)} $\Rightarrow$ \textup{(ii)} $\Rightarrow$ \textup{(iv)} in Theorem~\ref{thm:main}]
The first implication follows from Lemma~\ref{lem:split}. Suppose \textup{(ii)} holds. By the same lemma and Proposition~\ref{prop:affine}, $A=b+cx$, so $A$ extends smoothly to $\clo$. For the actual datum $\varphi=1$ we have $h_1=F$ by the defining property of the projection. Thus $AF$ is harmonic in $\Om$. Its continuous boundary values equal $1$ almost everywhere by the prescribed trace. They therefore equal $1$ everywhere on $\Si$. Dirichlet uniqueness gives
\[
                          AF=1\quad\text{on }\clo .
\]
It follows that $F$ is invertible there and $F^{-1}=A$ is harmonic. Theorem~\ref{thm:closed} now gives \textup{(i)}. This argument uses only the first multiplier and obtains interior invertibility from its trace.
\end{proof}

\begin{proof}[Proof of \textup{(i)} $\Rightarrow$ \textup{(iii)} and the Dirichlet assertion]
On $\ball$ we have $F=1/M$, $\nu(y)=(y-a)/R$, and $L=\overline\nu/M$ on the boundary. The required multipliers are
\begin{equation}\label{eq:ballAB}
                  A=M,\qquad B=M(x-a)/R .
\end{equation}
They have the required traces and satisfy \eqref{eq:leftmult} and \eqref{eq:rightmult}. For $d>2$ they are unique since any other such pair is affine with the same boundary values. The two terms are harmonic for all $L^2$ data. Their traces sum to $\varphi$ by \eqref{eq:BL}. The bounded multipliers, the trace projection bounds and the Hardy maximal estimates yield
\begin{equation}\label{eq:dir}
   \|\nt(Ah_\varphi)\|_2+\|\nt(\overline{k_\varphi B})\|_2
               \le C_{\Om,a}\|\varphi\|_2 .
\end{equation}
Their sum is the unique harmonic extension with this trace and $L^2$ nontangential maximal function. In particular, all the preceding implications remain valid if the sum is required to be termwise harmonic.
\end{proof}

\subsection{Direct inversion and the second summand}

The boundary trace of $B$ in \eqref{eq:ballAB} also agrees with that of the pointwise inverse of $L$. Near the pole, however, the Cauchy singularity determines the leading term of that inverse on every smooth domain.

\begin{proposition}\label{prop:direct}
If $d>2$, the inverse $L(x)^{-1}$ exists near $a$ off the pole and fails to be harmonic there. Even with almost everywhere invertible boundary traces, the direct use of the interior inverses in \eqref{eq:fixed} cannot give termwise harmonicity for all smooth data.
\end{proposition}
\begin{proof}
Let $z=x-a$ and $\lambda(z)=E(z)^{-1}=\sigma|z|^{d-2}z$. By \eqref{eq:kernels},
\[
 L(x)^{-1}=(1-\lambda(z) R_a(x))^{-1}\lambda(z)
           =\lambda(z)+O(|z|^{2d-2}).
\]
To control two derivatives, write $z=r\theta$ and vary $\theta$ in a fixed compact annulus about the unit sphere. The exact difference is
\[
 (1-\lambda R_a)^{-1}\lambda R_a\lambda
   =r^{2d-2}H(r,\theta).
\]
Here $H$ is smooth with bounded derivatives for small $r\ge0$, since $\lambda(r\theta)=r^{d-1}\lambda(\theta)$ and the matrix inverted at $r=0$ is the identity. Differentiating in the annular variable with $r$ fixed costs $r^{-1}$ per spatial derivative. Thus the second derivatives of the remainder are $O(|z|^{2d-4})$. Direct differentiation of the leading term gives
\[
       \Delta\lambda(z)=2\sigma(d-1)(d-2)|z|^{d-4}z .
\]
The leading term dominates for all sufficiently small $z\ne0$, ruling out either monogenic inverse equation there. At any such fixed $x$, if all $k_\varphi L^{-1}$ had vanishing Laplacian at $x$, approximation of the right test $1$ in Lemma~\ref{lem:dense} would give $\Delta L^{-1}(x)=0$. Thus at each of these points some smooth datum violates termwise harmonicity.
\end{proof}

On the unit ball at the origin $L(x)=E(x)$. The datum $\varphi(y)=\overline y$ gives $\overline\varphi L=1/\sigma$ on the sphere, hence $k_\varphi=1/\sigma$. Thus \eqref{eq:ballAB} yields $\overline x$ for the second term, while $\overline{k_\varphi L^{-1}}=|x|^{d-2}\overline x$. Their traces coincide. For $d>2$ the two extensions differ at every nonzero interior point, and only the first is harmonic.

There is a further question even for the harmonic extension on a ball. Bernstein and Lanzani \cite[p.~623]{BL} ask whether the second summand of their formula~(5.2) is the conjugate of a right monogenic field.

\begin{proposition}\label{prop:second}
Let $d>2$ and $\Om=B(a,R)$. With the multipliers in \eqref{eq:ballAB}, the second summand $\overline{k_\varphi B}$ is the conjugate of a right monogenic field if and only if it vanishes identically, or equivalently if $\varphi$ is a left Hardy trace.
\end{proposition}
\begin{proof}
Translate and scale to the unit ball. Absorb the constant $M$ into the right monogenic field $k$. Write $x=x_0+v$, $v=\sum_{j>0}x_je_j$. Since $xe_j=e_j\overline x-2x_j$ for $j>0$, we obtain
\[
        (kx)D=2(\partial_0 k)v-2\sum_{j>0}x_j\partial_j k+(1-n)k .
\]
Expand $k$ near the real axis as $\sum_{m\ge0}k_m(x_0,v)$ in homogeneous degrees of $v$. If $(kx)D=0$, then
$(2m+n-1)k_m=2(\partial_0 k_{m-1})v$, with $k_{-1}=0$. Induction gives $k_m=0$ for all $m$ when $n>1$. Analytic continuation gives $k=0$ on the ball. The final equivalence is \eqref{eq:orth} with $F$ constant.
\end{proof}

\section{Boundary orthogonality and integrability}\label{sec:boundary}

\subsection{Orthogonality and square integrability}

Suppose $F$ is invertible almost everywhere on $\Si$ and denote left multiplication by $F$ by $\mathcal M$. Multiplying the two summands in \eqref{eq:BL} by $F$ gives $\Pl(F\varphi)$ and $(I-\Pl)(F\varphi)$. Consequently, whenever the summands lie in $L^2$, they are orthogonal in the weighted inner product $\ip{u}{v}_F=\ip{\mathcal M u}{\mathcal M v}$.

The original inner product carries more geometric information. For two-sided NTA domains with Ahlfors regular boundary, Hofmann et al.\ \cite[Theorem~4.19]{HMMPT} characterize spheres and hyperplanes by orthogonality of the interior and exterior Clifford Hardy spaces. Here we test the summands obtained after division by a fixed kernel. Their orthogonality determines the pole as well as the domain.

\begin{theorem}\label{thm:unweighted}
Let $d\ge2$. Suppose $F$ is invertible almost everywhere on $\Si$. Then $\Om$ is a ball centred at $a$ if and only if, for every smooth datum $\varphi$, the two summands in \eqref{eq:BL} belong to $L^2(\Si)$ and are orthogonal in its unweighted real inner product.
\end{theorem}
\begin{proof}
Assume the stated integrability and orthogonality for all smooth data. The Pythagorean identity gives $\|T_a\varphi\|_2\le\|\varphi\|_2$ on smooth data. The bounded extension $T$ to $L^2$ satisfies $\mathcal M T=\Pl\mathcal M$. Injectivity of $\mathcal M$ gives $T^2=T$. A contractive idempotent on a real Hilbert space is orthogonal, as one sees by minimizing $\|u+t v\|^2$ for $u$ in its range and $v$ in its kernel. Taking adjoints yields
\[
        \Pl\mathcal M\mathcal M^*
        =\mathcal M T\mathcal M^*
        =\mathcal M\mathcal M^*\Pl .
\]
Thus $\Pl$ commutes with multiplication by $W=F\overline F$. By \eqref{eq:KS}, $\Pl-C_\ell=K(I-\Pl)$ is compact. Consequently the commutator of $C_\ell$ with left multiplication by $W$ is compact.

Write $M_W$ for left multiplication by $W$. In a boundary chart $\Psi$ centred at $p$ with isometric differential at zero, identify $\R^n$ with the tangent plane. Choose smooth compactly supported Clifford-valued functions $f,g$ with disjoint supports. Set $f_r(\Psi(rv))=r^{-n/2}f(v)$ and $g_r(\Psi(ru))=r^{-n/2}g(u)$, extending by zero. They have bounded $L^2$ norms and shrink to $p$, so testing against any fixed $L^2$ function gives weak convergence to zero. Thus $\ip{g_r}{[C_\ell,M_W]f_r}\to0$. The supports are separated in the rescaled coordinates. The half jump has no contribution and dominated convergence gives the pairing of $g$ and $f$ with kernel
\[
        \frac{[\overline{v-u}\,\nu(p),W(p)]}{\sigma|v-u|^d}.
\]
Here the two area factors and two normalizations leave $r^n$, cancelling the homogeneity of the kernel. The rescaled distances are comparable to $|u-v|$ and both area densities tend to one. Taking bumps near two distinct points and testing against arbitrary constant Clifford coefficients gives $[\bar\tau\nu(p),W(p)]=0$ for each tangent vector $\tau$. The normal contributes the identity, so the commutation holds for every paravector. Since $\bar\nu y=2\ip{\nu}{y}-\bar y\nu$, the products $(\bar x\nu)(\bar\nu y)=\bar x y$ commute with $W(p)$. Taking $x=1$ gives centrality.

Now $\Pl W=W$ since $\Pl 1=1$. The harmonic extension of this trace is left monogenic and takes its values in the self-adjoint centre, a real linear subspace. In $\Cl$ this subspace consists of scalars, with the additional basis element $e_1\cdots e_n$ when $n\equiv3\bmod4$. This follows by commuting the standard blades with the generators and applying conjugation. In the latter case the two Dirac derivatives have disjoint grades $0,1$ and $n-1,n$. Thus each coefficient has zero gradient. It follows that the boundary value $W$ is a single constant on all components.

By almost everywhere invertibility and centrality, $\overline F F=W$ almost everywhere and hence everywhere on $\Si$. Equation~\eqref{eq:basic} gives $F(a)=MW$. In matrix notation the maximum principle for $|Fq|^2$ for each constant column $q$ implies $M^2 W^2\le W$. On the other hand $MW\ge M^{-1}I$ by \eqref{eq:lower}. Hence $W=M^{-2}I$ and $F$ is constant by the equality case. Lemma~\ref{lem:column} applies. Conversely at a ball centre the operators in \eqref{eq:BL} are $\Pl$ and $I-\Pl$.
\end{proof}

We next retain only the square integrability of the first summand. This condition tests the boundary inverse even though we cannot use an unbounded inverse trace as a smooth datum. We need no information about invertibility in $\Om$.

\begin{proposition}\label{prop:integrability}
If $F$ is invertible almost everywhere on $\Si$, then
\[
 T_a\varphi\in L^2(\Si)\quad\text{for all }\varphi\in C^\infty(\Si;\Cl)
        \quad\Longleftrightarrow\quad F^{-1}|_\Si\in L^2(\Si).
\]
\end{proposition}
\begin{proof}
The reverse implication follows from Lemma~\ref{lem:smooth}. For necessity, fix $p\in\Si$. The datum
\[
 g_p(y)=1-\overline{\nu(y)}\nu(p)
\]
satisfies $g_p(p)=0$ and $\Pl g_p=1$. Indeed, the second term is $J^{-1}$ applied to the constant right Hardy trace $\overline{\nu(p)}$.

We first remove a neighbourhood of $p$ without losing invertibility of the projection at $p$. Let $\chi_r$ equal one on $B(p,r)$, vanish outside $B(p,2r)$ and have derivative bounded by $C/r$. Then $u_r=\chi_r g_p$ on $\Si$ has supremum norm $O(r)$ and bounded Lipschitz seminorm. For $0<\alpha<1$, interpolation gives $\|u_r\|_{C^\alpha}=O(r^{1-\alpha})$. For smooth $u$ we have
\[
 \|C_\ell^*u\|_\infty\le C_\alpha\|u\|_{C^\alpha}.
\]
Indeed, subtract $u(x)$ at the point of evaluation. The difference contributes an integrable kernel of size $O(|x-y|^{\alpha-n})$, while the constant part is $(C_\ell^*1)(x)u(x)$. By \eqref{eq:KS} and the bounded inverse of $I+K$ on continuous functions, $\|\Pl u_r\|_\infty\to0$. Fix $r$ so that $g=(1-\chi_r)g_p$ has $\Pl g(p)$ invertible.

We next approximate $g$ by actual inputs. Write $\ell_F$ for the real matrix of left multiplication by $F$, $g_F=\det\ell_F$, and $\mathbf1$ for the coefficient vector of the unit. Identifying coefficient vectors with algebra elements, set
\[
 \varphi_j=\frac{g_F}{g_F^2+j^{-1}}
     \big(\operatorname{adj}(\ell_F)\mathbf1\big)g,\qquad
 F\varphi_j=\frac{g_F^2}{g_F^2+j^{-1}}g .
\]
These data are smooth. The differences $v_j=F\varphi_j-g$ vanish on a fixed neighbourhood of $p$ and tend to zero in $L^2$ by dominated convergence.

Here is a local estimate that justifies evaluation after projection. Let $U$ be a relatively open neighbourhood of $p$ separated from $\operatorname{supp}g$, and set $w_j=\Pl v_j$. On $U$ the equation $w_j=C_\ell^*v_j-Kw_j$ has first term bounded by $C_U\|v_j\|_2$. Write
\[
 d_U(x)=\min\{1,\operatorname{dist}(x,\Si\setminus U)\},\qquad
 A_j=\sup_{x\in U} d_U(x)^n |w_j(x)|.
\]
We may take $U$ proper. Each $A_j$ is finite by smoothness. Split the integral for $Kw_j(x)$ at $\eta d_U(x)$, where $0<\eta<1/2$. In the near part $d_U(y)\ge d_U(x)/2$, and the integral of the kernel norm is at most $C\eta d_U(x)$ by Lemma~\ref{lem:smooth}. In the far part the kernel norm is bounded by $C(\eta d_U(x))^{1-n}$. Multiplication by $d_U(x)^n$ and taking suprema give
\[
 A_j\le C_U\|v_j\|_2+C'\eta A_j+C_\eta\|w_j\|_1 .
\]
Choose $\eta$ with $C'\eta<1/2$. Since $\|w_j\|_1\le M^{1/2}\|v_j\|_2$, we have $w_j(p)\to0$.

Thus for some $j$ the function $\Pl(F\varphi_j)$ is invertible at $p$ and its inverse is bounded on a smaller neighbourhood. There
\[
             F^{-1}=(T_a\varphi_j)\big(\Pl(F\varphi_j)\big)^{-1}
                         \quad\text{almost everywhere}.
\]
A finite cover gives the required integrability.
\end{proof}

\subsection{The planar classification}\label{sec:plane}

For smooth data on a simply connected planar domain, Bernstein and Lanzani \cite[Theorem~2.1 and (2.3)]{BL} recall Bell's representation at an arbitrary pole. We ask when even its first multiplier can exist with the prescribed trace.

\begin{theorem}[Planar classification]\label{thm:plane}
Let $d=2$ and suppose $\Si$ has $b$ connected components. Fix $a\in\Om$. The following are equivalent.
\begin{enumerate}
\item[\rm (a)] There is a multiplier $A$ with trace $F^{-1}$ for which $Ah_\varphi$ is harmonic for every smooth datum.
\item[\rm (b)] There are fixed multipliers $A,B$ with the prescribed inverse traces for which \eqref{eq:fixed} is harmonic for every smooth datum.
\item[\rm (c)] The boundary is connected.
\end{enumerate}
Thus a representation at one pole gives representations at every pole. The multipliers in \textup{(b)} are $1/F$ and $1/L$, the latter extended by zero at $a$. The representation gives the unique $L^2$ Dirichlet solution. Unweighted orthogonality still requires a disc centred at the pole.
\end{theorem}

\begin{proof}
Here $\Cl=\C$. With the normalization in \eqref{eq:kernels}, $L$ has residue $1/(2\pi)$ at $a$. By Bell's zero count \cite[Theorem~13.1]{BellBook}, the classical \Sz{} kernel has $b-1$ interior zeros counted with multiplicity. It has no boundary zeros, and the Garabedian kernel has no zeros off its pole \cite[pp.~2--3 of the author's version]{Bell}.

Lemma~\ref{lem:split} and Proposition~\ref{prop:affine} give holomorphic multipliers. The holomorphic function $AF-1$ has zero angular limits almost everywhere. To use the angular uniqueness theorem of Lusin and Priwaloff \cite[\S14]{LP}, take a smooth simply connected subdomain sharing an open boundary arc with $\Om$. A Riemann map from the disc extends smoothly to this arc with nonvanishing derivative, so it preserves nontangential approach and boundary null sets there. The disc theorem gives $AF=1$ on the subdomain, and analytic continuation gives the identity on $\Om$. No growth assumption on $A$ is needed. Hence $F$ has no interior zeros, so $b=1$. Under \textup{(b)} apply the same argument to $(z-a)(BL-1)$, which is holomorphic across $a$. This gives $BL=1$ off the pole and $B(a)=0$.

Conversely, if $b=1$, both reciprocals have bounded holomorphic extensions in $\Om$ with the stated convention at $a$. Thus $Ah_\varphi$ and $k_\varphi B$ are holomorphic for every $L^2$ datum. In particular,
\[
 \begin{aligned}
 \|\nt(Ah_\varphi)\|_2+\|\nt(\overline{k_\varphi B})\|_2
 &\le C_\Om\big(\|A\|_\infty\|F\varphi\|_2+
              \|B\|_\infty\|\overline\varphi L\|_2\big)\\
 &\le C_{\Om,a}\|\varphi\|_2 ,
 \end{aligned}
\]
by the Hardy maximal estimates and contractivity of the projections. The trace identity \eqref{eq:BL} and Dirichlet uniqueness complete the representation. The orthogonality assertion is Theorem~\ref{thm:unweighted}.
\end{proof}

\section{Rigidity under interior invertibility}\label{sec:moderate}

Throughout this section $d\ge3$. The first-order identity uses boundary derivatives of the test field, yet an interior inverse may grow without bound at the boundary. We first prove a version of reproduction in which the test is evaluated only on interior surfaces.

\subsection{Reproduction and single-column rigidity}\label{sec:singular}

Choose $\rho$ as in Section~\ref{sec:prelim}, with $\Om=\{\rho<0\}$. For sufficiently small $t>0$ put
\[
 \Om_t=\{x\in\Om:\delta(x)>t\}=\{\rho<-t\},\qquad
 \Si_t=\partial\Om_t .
\]
Then $a\in\Om_t$. The normal parametrization $y\mapsto y-t\nu(y)$ identifies all components of $\Si$ with those of $\Si_t$. Its area Jacobian tends uniformly to one as $t\downarrow0$. On the collar put $N=\gamma(\nabla\rho)$, so that $N^2=I$ and $N$ represents the outer normal on each $\Si_t$. We use $g\D=\sum_j(\partial_jg)\gamma_j$ for the positive right Dirac operator.

\begin{lemma}[Reproduction for tests of polynomial growth]\label{lem:singular}
Let $g:\Om\to\End(S)$ be $C^1$ with $g\D=0$. Suppose $|g(x)|\le C\delta(x)^{-m}$ near $\Si$ for some finite $m$. Then
\begin{equation}\label{eq:singular}
              g(a)=\lim_{t\downarrow0}\int_{\Si_t}gF\dS .
\end{equation}
No boundary trace of $g$ is required.
\end{lemma}

\begin{proof}
Increase $m$ if necessary to make it a nonnegative integer. For harmonic functions of polynomial growth, the existence of distribution boundary values follows from Straube \cite[Theorem~1.1]{Straube}. Here we prove the specific estimate needed for the kernel pairing directly by Stokes' formula. For each smooth matrix field $B$ on $\clo$ we claim that
\begin{equation}\label{eq:flux-uniform}
  \sup_{0<t<t_0}\left|\int_{\Si_t}gNB\dS\right|<\infty .
\end{equation}
For a smooth matrix field $A$ define
\[
 I_k(A,t)=\int_{\Om_t}(\rho+t)^k gA\,dx .
\]
At $k=m$ the integrals are uniformly bounded, since $|\rho+t|\le\delta$ in the inner collar. Suppose $I_{k+1}$ is uniformly bounded for each smooth input. Take $B_1=NA$ near $\Si$ and extend it smoothly with a cutoff supported in the collar. Stokes' formula applied to $(\rho+t)^{k+1}B_1$ gives
\[
 (k+1)I_k\big(\gamma(\nabla\rho) B_1,t\big)
       =-I_{k+1}(\D B_1,t).
\]
The boundary term vanishes and $\gamma(\nabla\rho) B_1=A$ near $\Si$. The difference $A-\gamma(\nabla\rho) B_1$ is supported in a fixed compact subset of $\Om$, so $I_k(A,t)$ is uniformly bounded as well. Descending to $k=0$ and using $\int_{\Si_t}gNB\dS=I_0(\D B,t)$ proves \eqref{eq:flux-uniform}. If $B$ vanishes on $\Si$, write $B=\rho B_2$ near $\Si$ by smooth division in the normal variable and extend $B_2$ by a cutoff. The same flux is then $O(t)$.

Now set $\mathcal L=L\gamma_0$. We have
\[
 \mathcal L-\E(\cdot-a)=-R_a\gamma_0,\qquad
 \mathcal L\D=0\ \text{off }a,\qquad
 \mathcal L N=F^*\ \text{on }\Si .
\]
The factor $\gamma_0$ converts the original right equation into the positive one. Thus $\mathcal L^*-\E(\cdot-a)$ is left monogenic on the whole domain. The right Cauchy formula and Stokes' formula for this regular part give
\[
 g(a)=\int_{\Si_t}gN\mathcal L^*\dS .
\]
The field $\mathcal L^*-NF$ vanishes on $\Si$ and is smooth on a collar. After a cutoff away from the pole it can serve as $B$ in the preceding vanishing estimate. Since $N^2=I$ on $\Si_t$, the difference between this last integral and $\int_{\Si_t}gF\dS$ is $O(t)$.
\end{proof}

We can now apply the first-order argument to a single column, even if the column has no classical boundary values.

\begin{theorem}\label{thm:onecolumn}
Suppose that a harmonic column $U$ satisfies $F(x)U(x)=q$ throughout $\Om$ for some fixed $0\ne q\in S$. If $|U(x)|\le C\delta(x)^{-m}$ near $\Si$ for some finite $m$, then $\Om$ is a ball centred at $a$. In particular, when $F$ is invertible in $\Om$, it suffices that one column $F^{-1}q$ be harmonic and have the stated growth.
\end{theorem}
\begin{proof}
For each real component $v$ of $U$ take $g=(d-2)v+X(\D v)$, the adjoint of the test in the proof of Theorem~\ref{thm:identity}. Then $g\D=0$. The interior gradient estimate on $B(x,\delta(x)/2)$ shows that $g$ has at most polynomial growth. Applying Lemma~\ref{lem:singular} and combining the components as in Theorem~\ref{thm:identity} gives
\[
 (d-2)U(a)=\lim_{t\downarrow0}\int_{\Si_t}
        \big[(d-2)FU+X\D(FU)\big]\dS .
\]
Since $FU=q$ and $|\Si_t|\to M$, this says $U(a)=Mq$. Hence $F(a)q=M^{-1}q$. Pairing \eqref{eq:lower} with $q$ gives $Fq=M^{-1}q$ on $\Si$ and then throughout $\Om$ by harmonicity. Lemma~\ref{lem:column} finishes the proof.
\end{proof}

\subsection{Boundary growth and completion of the proof}

Now assume that $F$ is invertible in $\Om$ and set $G=F^{-1}$. In the faithful real regular representation write $g=\det F$ and
\[
 \mathcal Z_\infty=\{p\in\Si:\partial^\beta g(p)=0
                                  \text{ for every multi-index }\beta\}.
\]
These derivatives include normal derivatives taken from the closed domain. By positivity at $a$ and connectedness, $g>0$ in $\Om$. Choose $C_0$ so that $b=C_0-\log g\ge1$ throughout $\Om$.

\begin{proposition}\label{prop:flat}
If $G$ is harmonic, then $b$ is harmonic. Under this hypothesis, $\mathcal Z_\infty=\varnothing$ if and only if $G$ has at most polynomial growth in $\delta^{-1}$. Either of these equivalent conditions implies that $\Om$ is a ball centred at $a$.
\end{proposition}
\begin{proof}
Differentiating the inverse twice, using $\Delta F=0$, gives
\[
  0=\Delta G=2G\Big(\sum_j F_j G F_j\Big)G,\qquad
  \Delta\log g=-\tr\Big(G\sum_j F_j G F_j\Big)=0 .
\]
At a point of finite order, some directional derivative of $g$ of order $k$ is bounded away from zero in a relative neighbourhood. For $k\ge1$, take a $k$th difference on a segment of length $\delta(x)/4$ in that direction starting at $x$. Its integral formula gives a point $y$ in the segment with $g(y)\ge c\delta(x)^k$. The case $k=0$ is immediate. Harnack's inequality for $b$ in $B(x,\delta(x)/2)$ now bounds $b(x)$ by $C(1+\log(1/\delta(x)))$. A finite covering and the bounded adjugate give the growth bound for $G$. Conversely a polynomial bound gives a power lower bound on $g$ by taking determinants, impossible on the inward normal at a flat point. Theorem~\ref{thm:onecolumn} completes the proof.
\end{proof}

It remains to pass from the boundary hypothesis on $T_a$ to growth control in $\Om$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Suppose \textup{(v)} holds. Proposition~\ref{prop:integrability} gives $(F|_\Si)^{-1}\in L^2$. If $p\in\mathcal Z_\infty$, Taylor's formula implies $|g(y)|^{1/N_S}\le C_k|y-p|^k$ on $\Si$ for every integer $k$, with $N_S=\dim S$. The smallest singular value of $F(y)$ is at most $|g(y)|^{1/N_S}$. Thus almost everywhere near $p$ the inverse has norm at least $c_k|y-p|^{-k}$, by equivalence of the finite-dimensional norms. For $2k\ge d-1$ this contradicts square integrability. Now Proposition~\ref{prop:flat} gives \textup{(i)}.

Conversely a ball centred at $a$ has constant $F$ and $T_a=\Pl$ on all $L^2$. Theorems~\ref{thm:closed} and~\ref{thm:unweighted} and Section~\ref{sec:fixed} give the remaining implications. In each case necessity used only smooth data, and sufficiency gives all $L^2$ data. Either inverse equation implies harmonicity, and the constant inverse on a centred ball satisfies both.
\end{proof}

The next consequence describes what would have to fail on a domain other than a ball centred at $a$. Both summands fail the integrability test for the same datum.

\begin{corollary}\label{cor:bad}
Suppose $F$ is invertible throughout $\Om$ and $G$ is harmonic there. If $\Om$ is not a ball centred at $a$, the boundary inverse exists almost everywhere, but there is a smooth $\varphi$ for which neither term of \eqref{eq:BL} belongs to $L^2(\Si)$.
\end{corollary}
\begin{proof}
We first bound the mass of $b$ on $\Si_t$. Put
\[
 \psi=\rho-\tfrac{C}{2}\rho^2,\qquad
 \Delta\psi=(1-C\rho)\Delta\rho-C|\nabla\rho|^2.
\]
Choose $C>0$ large enough for $\Delta\psi<0$ near $\Si$. On $\Si_t$ the function $\psi$ is constant and $\partial_\nu\psi=1+Ct$. Green's identity, with $\Delta b=0$ and $\int_{\Si_t}\partial_\nu b\,\dS=0$, gives
\[
 (1+Ct)\int_{\Si_t} b\,\dS
   =\int_{\Om_t} b\,\Delta\psi\,dx
   \le \int_{\Om} b\,(\Delta\psi)_+\,dx <\infty .
\]
The last integral is over a fixed compact subset of $\Om$. At each boundary zero of $g$ the inward normal limit of $b$ is infinite. Pulling the integrals back to $\Si$ and applying Fatou's lemma shows that the zero set has surface measure zero. Thus the boundary inverse exists almost everywhere. By Theorem~\ref{thm:main}\,\textup{(v)} the first term must fail to be square integrable for some smooth datum. Equation~\eqref{eq:BL} forces failure of the second term for the same datum.
\end{proof}

\section{Kernel invertibility and the choice of pole}\label{sec:poles}

The classification in Theorem~\ref{thm:main} uses a differential equation or a condition on the projected data. We first examine the weaker question of whether the two kernels admit pointwise division. We then vary the pole while keeping the domain fixed.

\subsection{A two-point criterion and nonball examples}\label{sec:interp}

The minimum-norm characterization of a reproducing kernel in a Clifford module is due in this setting to Cnops \cite[Theorem~1.1]{Cnops}. We impose a second point constraint to test invertibility of each of the two kernels. This test requires neither inverse equation.
For $x\in\Om\setminus\{a\}$ and $c\in\Cl\setminus\{0\}$ put
\[
 m_a(c)=\min_{h(a)=c}\|h\|_2^2,\qquad
 n_a(c)=\min_{g\in H_r^2}\|cE_a+g\|_2^2 ,
\]
where $h\in H_\ell^2$ and interior values are those of the Hardy extensions. Define $m_{a;x}(c)$ and $n_{a;x}(c)$ by imposing the respective additional constraints $h(x)=0$ and $g(x)=-cE(x-a)$.
\begin{proposition}\label{prop:interp}
Both $F(x)$ and $L(x)$ are invertible if and only if, for each such $c$,
\[
                   m_{a;x}(c)>m_a(c),\qquad n_{a;x}(c)>n_a(c).
\]
The two inequalities separately test $F(x)$ and $L(x)$.
\end{proposition}
\begin{proof}
The constraints define nonempty closed affine subspaces. For the first pair one can interpolate using a constant and a left monogenic polynomial $y_j-y_0e_j$ whose values at $a,x$ have invertible difference. For the second, a constant suffices. By \eqref{eq:repro} and \eqref{eq:lower} the unique first minimizer is $F F(a)^{-1}c$. The second is $g=-cR_a$, since $\Prt$ commutes with left multiplication by constants. Its residual is $cL$. Equality of either minimum with its constrained version means that the corresponding minimizer already satisfies the extra constraint. As $c$ varies these conditions detect the kernels of left multiplication by $F(x)$ and right multiplication by $L(x)$, respectively.
\end{proof}

\begin{example}[Invertibility without rigidity]\label{ex:perturb}
Let $a=0$ and let $\Si$ be the radial graph $(1+\eta(\theta))\theta$ over the unit sphere. For smooth $\eta$ of sufficiently small $C^2$ norm $\epsilon$, both $F$ on $\clo$ and $L$ on $\clo\setminus\{0\}$ are invertible. In fact,
\[
 \|\sigma F-1\|_{C(\clo)}+\|\sigma R_0\|_{C(\clo)}
   \le C_d\epsilon .
\]
To see this, extend $\eta$ homogeneously of degree zero and measure its $C^2$ norm on $1/2\le |x|\le 2$, an equivalent norm. On $\Si$ an unnormalized outward normal is
\[
 m(x)=x-(1+\eta(x))\nabla\eta(x),
 \qquad \nu(x)=m(x)/|m(x)|.
\]
Since $x\cdot\nabla\eta(x)=0$, we have $|m|=(1+\eta)(1+|\nabla\eta|^2)^{1/2}$ on the graph. Thus $\nu(x)-x$ has both supremum and Lipschitz norms $O(\epsilon)$. Taylor's formula gives, for $h=x-y$ with $x,y\in\Si$,
\[
 \begin{aligned}
 2m(x)\cdot h-|h|^2
 &=2(1+\eta(x))\big(\eta(x)-\eta(y)-\nabla\eta(x)\cdot h\big)\\
 &\quad-(\eta(x)-\eta(y))^2
 =O(\epsilon |h|^2).
 \end{aligned}
\]
For $|h|\ge1/4$ the same bound follows directly from the uniform estimates. Normalizing preserves the error bound. Hence the numerator in the kernel of $K$, up to sign, is
\[
 2\nu(x)\cdot h-|h|^2+
 \bar h\big[(\nu(y)-y)-(\nu(x)-x)\big]=O(\epsilon|h|^2).
\]
The graph maps are uniformly bi-Lipschitz with bounded area densities. Integration of $|h|^{2-d}$ therefore gives $\|K\|_{C^0\to C^0}\le C_d\epsilon$. As $\sigma q_0=1+O(\epsilon)$, the equation $(I+K)F=q_0$ gives the asserted estimate for $F$ on $\Si$. There $R_0=J(q_0-F)$, so the same estimate holds for $R_0$. Harmonicity carries both estimates into the interior.

For small $\epsilon$, $F$ is therefore invertible on $\clo$. The factor $1-E(x)^{-1}R_0(x)$ is also invertible there, since $E(x)^{-1}=\sigma |x|^{d-2}x$ extends by zero at the origin and is uniformly bounded on these domains. Factoring $L=E(1-E^{-1}R_0)$ proves the claim. For instance, $|x|^2+t x_0^2<1$ with $t>0$ sufficiently small gives a nonball on which both tests in Proposition~\ref{prop:interp} hold for every $x\ne0$ in the domain.
\end{example}

\subsection{Local inverse equations and the pole}\label{sec:points}

For the rest of this section let $d\ge3$. Since $F(a)$ is positive definite in the matrix representation, the inverse exists near $a$ for every pole. In dimensions three and four the existence of a monogenic inverse even on a small open set has a global consequence.

\begin{theorem}[Local monogenic inverses]\label{thm:interior}
Let $d=3$ or $4$. Suppose $F$ is invertible on a nonempty open subset of $\Om$ and that $D(F^{-1})=0$ or $(F^{-1})D=0$ there. Then $\Om$ is a ball centred at $a$.
\end{theorem}

Appendix~\ref{app:low} proves the theorem by reducing the two equations to a common quaternionic argument. In all dimensions $d\ge3$, a calculation at the pole excludes a full boundary collar. We differentiate in the field variable $x$ with the pole $a$ held fixed.

\begin{proposition}\label{prop:collar}
There exists $\delta_0>0$ such that $\Delta_x(S_a(x)^{-1})|_{x=a}\ne0$ for every $a\in\Om$ with $\delta(a)<\delta_0$. In particular, no domain in the present class satisfies either local monogenic inverse equation near every pole.
\end{proposition}
\begin{proof}
Use the notation $F_a$ to indicate the variable base point. For $a=p-s\nu(p)$ put $a'=p+s\nu(p)$ and $B_a(x)=-\E(x-a')\gamma(\nu(p))$. This field is left monogenic in the domain. With $r=|y-p|$ the boundary data satisfy
\[
    |q_a(y)-B_a(y)|\le C r(r+s)^{1-d}.
\]
Indeed, the normal changes by $O(r)$, the normal component of $y-p$ is $O(r^2)$, and the squared distances to the two poles differ by $O(sr^2)$. The anticommutator of the two vector factors gives twice their scalar product. Integrating the squared bound in a boundary chart gives
\[
 s^{d-1}\|q_a-B_a\|_2^2
 \le C s^{d-1}\left(1+\int_0^1\frac{r^d}{(r+s)^{2d-2}}\,dr\right)
 =O(s).
\]
Since $F_a=\Pl q_a$ and $\Pl B_a=B_a$, the same bound holds for $F_a-B_a$. Cauchy reproduction followed by differentiation at $a$ gives
\[
 s^{d-1+j}|\nabla^j(F_a-B_a)(a)|=O(\sqrt{s}),\qquad 0\le j\le2.
\]
Indeed the $L^2$ norm of the $j$th differentiated Cauchy density is $O(s^{-(d-1)/2-j})$, using the same chart and the bound $C(r+s)^{1-d-j}$. All estimates are uniform by compactness. The scaled value $s^{d-1}B_a(a)=2^{1-d}I/\sigma$ is invertible. In the rescaled variable $\xi=(x-a)/s$, inversion is smooth on a neighbourhood of the bounded two-jets of $s^{d-1}B_a(a+s\xi)$ at zero. Hence the inverse jets differ by $O(\sqrt{s})$. Since
\[
 B_a(x)^{-1}=-\sigma\gamma(\nu(p))\gamma(x-a')|x-a'|^{d-2},
\]
we obtain
\[
   \left.\Delta_x F_a(x)^{-1}\right|_{x=a}
    =2\sigma(d-1)(d-2)(2s)^{d-3}I+o(s^{d-3}).
\]
Here $p$ can be chosen as the unique nearest boundary point for every $a$ in a sufficiently thin collar. The remainder is uniform in $p$, and the leading coefficient is positive for $d\ge3$.
\end{proof}

\begin{corollary}\label{cor:quantifiers}
A ball in dimension $d\ge3$ admits only its centre as a pole for which the inverse is harmonic on a nonempty open set. In dimensions three and four, existence of even one pole with either local monogenic inverse equation characterizes balls among all the domains considered here.
\end{corollary}
\begin{proof}
On the unit ball the kernel in the positive representation is
\[
 F_a(x)=\frac{I-\gamma(x)\gamma(a)}
 {\sigma(1-2x\cdot a+|x|^2|a|^2)^{d/2}} .
\]
For $a\ne0$ this is a Cauchy field with exterior pole $a/|a|^2$ times a constant matrix, and its boundary value is $q_a$. The numerator times its adjoint is $(1-2x\cdot a+|x|^2|a|^2)I$, strictly positive on the closed ball. Apply Theorem~\ref{thm:closed} and use translations and dilations. The low-dimensional assertion follows from Theorem~\ref{thm:interior}.
\end{proof}

\section{Conclusion}\label{sec:conclusion}

Theorems~\ref{thm:main} and~\ref{thm:plane} answer the harmonic representation question of Bernstein and Lanzani \cite[p.~623, (5.7)]{BL} for fixed multipliers with the prescribed inverse traces. In dimension $d\ge3$, the representation gives the $L^2$ Dirichlet solution precisely on a ball centred at the prescribed pole. Harmonicity of the first summand alone for every smooth datum already forces this geometry. In the plane, connectedness of the boundary is necessary and sufficient, and every interior pole then gives a representation.

The distinction between boundary division and interior extension is visible even on the unit ball. With pole at the origin and boundary datum $\varphi(y)=\overline y$, the linear multiplier in \eqref{eq:ballAB} gives the harmonic extension $\overline x$ in the second summand. Substituting the interior Garabedian inverse gives $|x|^{d-2}\overline x$ with the same trace. For $d\ge3$ this field fails to be harmonic at every nonzero interior point.

The link to the inverse problem posed in \cite[p.~614]{BL} is the equality case of the diagonal estimate \eqref{eq:lower}. In dimensions $d\ge3$, the first-order reproducing identity forces this equality whenever the \Sz{} kernel is invertible on the closure and its inverse is harmonic on a nonempty open subset. In dimensions three and four, either local monogenic inverse equation alone suffices (Theorem~\ref{thm:interior}). Reproduction on interior surfaces extends the argument to fields with boundary singularities. For $d\ge3$, a single harmonic column $U$ of at most polynomial growth satisfying $S_a U=q$ for a fixed $q\ne0$ gives equality in the direction of $q$ and hence forces $\Om$ to be a ball centred at $a$ (Theorem~\ref{thm:onecolumn}).

\section*{Declarations}

\textbf{Data and code availability.} The proofs in this article require no external datasets. The main results have been formalized in Lean~4 using Mathlib. The source code and instructions for reproducing the verification are available in the GitHub repository \url{https://github.com/renhu9120/clifford-szego-ball-rigidity}.

\textbf{Use of generative AI.} The authors used OpenAI tools, including Codex, to search the literature, check mathematical arguments, and Lean formalization. The authors take full responsibility for the mathematical arguments, the formalization, and the final text.

\appendix
\section{The two inverse equations in dimensions three and four}\label{app:low}

We prove Theorem~\ref{thm:interior}. We work first on a nonempty open set where $F$ is invertible and the specified inverse equation holds. A polynomial identity obtained there will extend to all of $\Om$.

In dimension three $\mathrm{Cl}_{0,2}=\mathbb H$. In dimension four the two maps sending the generators to $i,j,\pm k$ identify $\mathrm{Cl}_{0,3}$ with $\mathbb H\oplus\mathbb H$. In dimension four fix the summand with $+k$. Let $\Pi$ be left multiplication by its central idempotent, and take $\Pi=I$ in dimension three. In the regular representation $\Pi$ is an orthogonal projection commuting with $F$ and $F^*$. Denote the quaternionic component of $F$ by $f$ and write
\[
                 D_0=\partial_0+i\partial_1+j\partial_2+k\partial_3
\]
with the last term omitted in dimension three.

\begin{lemma}\label{lem:square}
If $D_0(f^2)=0$ on a nonempty open subset, then $\Om$ is a ball centred at $a$.
\end{lemma}
\begin{proof}
Analytic continuation gives $\D(F^2\Pi)=0$ throughout $\Om$. Apply Theorem~\ref{thm:identity} to $U=F\Pi$ to get $\int_\Si F^2\Pi\dS=F(a)\Pi$. With $N=F\Pi$, comparison with \eqref{eq:basic} gives
\[
        \int_\Si\tr(N^2)\dS=\int_\Si\tr(N^*N)\dS .
\]
Thus $\int_\Si\tr((N-N^*)^*(N-N^*))\dS=0$. The equality $N=N^*$ extends to the interior by harmonicity. Both $N$ and $N^2$ are harmonic, whence $0=\Delta N^2=2\sum_j N_j^2$. Each $N_j$ is self-adjoint, so $N$ is constant. Lemma~\ref{lem:column} applies to any nonzero column in the image of $\Pi$.
\end{proof}

\noindent\emph{The left equation.}
Set $W_j=f_j f^{-1}$ and let $e_j$ here denote the corresponding quaternionic basis elements, including $e_0=1$. If $D_0(f^{-1})=0$, then
\[
       \sum_j e_j W_j=0,\qquad
       \sum_j e_j f^{-1}W_j=0 .
\]
The identity $f=2\Re f-|f|^2 f^{-1}$ gives $\sum_j e_j f W_j=0$. Thus $D_0(f^2)=(D_0 f)f+\sum_j e_j f W_j f=0$ and Lemma~\ref{lem:square} applies.

\noindent\emph{The right equation.}
Suppose now that $f^{-1}D_0=0$. On a connected open ball where the hypotheses hold write $b'=\log|f|$, $b'_j=\partial_j b'$ and $W_j=f_j f^{-1}=b'_j+w_j$, with $w_j$ imaginary.

Conjugating the right equation yields $\overline D_0(f/|f|^2)=0$. Together with $D_0f=0$ this gives $W_0=\overline D_0 b'$. The two harmonic fields $f$ and $f/|f|^2$ imply
\[
             \Delta b'=0,\qquad \sum_j |W_j|^2=2|\nabla b'|^2.
\]
Indeed $\Delta(e^{-2b'}f)=0$ paired with $f$ gives $\Delta b'=0$, using $\Re(f_j\bar f)=b'_j|f|^2$. The second identity follows by taking the Laplacian of $|f|^2=e^{2b'}$.

In dimension three the $i,j$ components of $W_0+iW_1+jW_2=0$ force the $k$ components of $w_2,w_1$ to vanish. Hence the two sides of
\begin{equation}\label{eq:maurer}
            \partial_\ell W_j-\partial_j W_\ell=[W_\ell,W_j]
\end{equation}
belong to orthogonal imaginary subspaces. All $w_j$ are collinear.

In dimension four set $v=\nabla_y b'$ and let $B$ have rows $w_1,w_2,w_3$. The scalar and vector parts of $D_0f=0$ give $\tr B=b'_0$ and $B=B^T$. The norm identity gives $\|B\|_{\rm HS}^2=(b'_0)^2$. For $\ell=0$ the imaginary parts on the left of \eqref{eq:maurer} form the symmetric matrix $\partial_0B+\operatorname{Hess}_y b'$. The rows on the right are $-2v\times w_j$. At a point where $v\ne0$ rotate the spatial and imaginary bases together so $v$ lies along the third axis. Symmetry gives $B_{13}=B_{23}=0$ and $B_{11}+B_{22}=0$. Thus $B_{33}=b'_0$ and the squared norm forces all other entries to vanish. The $w_j$ are again collinear on this open set. If $v$ vanishes identically on the chosen ball, then $b'=\beta x_0+\beta_0$ there by harmonicity. The identity $|f|^2=\exp(2\beta x_0+2\beta_0)$ extends to all of $\Om$ by real analyticity. Hence $f$ has a bounded inverse on the whole domain, and this inverse is harmonic by continuation of the local equation. Choose $q\ne0$ in the image of $\Pi$. In that summand the inverse applied to $q$ defines a bounded harmonic column $U$ with $FU=q$. Theorem~\ref{thm:onecolumn} applies without a global inverse on the other summand.

In either dimension, where some $w_j\ne0$ write $w_j=p_j U$ with $U$ a unit imaginary quaternion. Projecting \eqref{eq:maurer} and $\sum_j(\partial_j W_j+W_j^2)=0$ perpendicular to $U$ gives
\[
       p_j\partial_\ell U=p_\ell\partial_j U,\qquad
                        \sum_j p_j\partial_j U=0 .
\]
At a point where some $p_j\ne0$ the first relations make all the derivatives of $U$ proportional to the same vector with coefficients $p_j$. The second relation forces that vector to be zero. Thus $U$ is locally constant. If all $w_j$ vanish on an open set, $D_0 f=0$ already forces constancy there. Otherwise integrating $f_j=W_j f$ on a small ball places $f$ in a fixed real plane $(\R+\R U) f(x_*)$. Analyticity preserves this plane on the whole domain. It contains $f(a)$, a nonzero real number by \eqref{eq:basic}, so the plane is $\R+\R U$. Now $f$ commutes with its derivatives, and $D_0(f^2)=2(D_0f)f=0$. Lemma~\ref{lem:square} proves the right-hand assertion as well.

\section{The normal times the projection under conformal maps}\label{app:conformal}

Here we give a weighted transformation law for the boundary operator mentioned in \cite[p.~623]{BL}. We use the conformal Hardy space framework of Qian and Ryan \cite{QR} and the isometry and kernel transformation in \cite[Theorem~2.1 and Corollary~2.2]{Cnops}. Write $M_\nu$ for left multiplication by the unit normal. The domains in the first part of this appendix are smooth and bounded.

Let $T:\Om\to\Om'$ be a M\"obius transformation smooth on the closures with smooth inverse, and write $dT=\lambda R$ with $R$ orthogonal. First consider compositions of translations, positive dilations, rotations and the paravector inversion $x\mapsto x^{-1}$. Write $R v=u v b$ using products of unit paravectors and set $w=\lambda^{(d-1)/2}$. On the respective boundary spaces introduce the maps
\[
   U_\ell h=w b(h\circ T),\qquad U_r k=w(k\circ T)u,\qquad
                      V_\ell g=w\overline u(g\circ T).
\]
For translations and dilations take $u=b=1$. For the rotation $v\mapsto s v s$ take $u=b=s$ with $s$ a unit paravector. Taking $s=\cos t+e_j\sin t$ generates the rotations of the $(0,j)$ planes, which together generate all rotations. For inversion take $u=-\bar s,\ b=\bar s$ with $s=x/|x|$ and $\lambda=|x|^{-2}$. In this case $wb=\bar x/|x|^d$ and $wu=-wb$, both monogenic on either side off the pole. For the generators the chain rule, using $R^{-1}e_j=\bar u e_j\bar b$, gives
\[
 D(U_\ell h)=w\lambda\bar u((Dh)\circ T),\qquad
 (U_r k)D=w\lambda((kD)\circ T)\bar b .
\]
The maps compose in pullback order. For the reflection $T(x)=-\bar x$ use the grade involution $\alpha(e_j)=-e_j$ for $j>0$, and take
$U_\ell h=\alpha(h\circ T)$, $U_r k=-\alpha(k\circ T)$, $V_\ell g=-\alpha(g\circ T)$. Differentiation in the reflected time coordinate gives the required preservation of monogenicity. This extra generator covers both orientations. A M\"obius map with a finite pole can be factored using a single inversion at that pole and similarities.

The boundary Jacobian is $w^2$. Thus both $U$ maps are real isometries onto the source spaces, and the chain rule and its inverse carry the respective Hardy subspaces onto one another. The transformed outward normal satisfies $\nu'\circ T=u\nu b$ in the two-factor case and $\nu'\circ T=-\alpha(\nu)$ for the reflection. Orthogonal projection and these formulas yield
\begin{equation}\label{eq:conformal}
 \begin{aligned}
  \Pl U_\ell&=U_\ell P_\ell', &\Prt U_r&=U_r P_r',\\
  M_\nu\Pl U_\ell&=V_\ell M_{\nu'}P_\ell', & J U_\ell&=U_r J' .
 \end{aligned}
\end{equation}
The input and output weights of the operator $M_\nu\Pl$ are thus specified separately.

For a ball and a half-space the same identities hold after removing the boundary pole from the area formula. We give the density argument at infinity. Smooth monogenic fields on the closed ball pull back to fields on the half-space of size $O((1+|x|)^{1-d})$, since the finite pole of the map from the half-space to the ball is outside the closed half-space. Their nontangential maximal functions satisfy the corresponding boundary estimate and belong to $L^2$. Conversely take the half-space $x_0>0$ and use the tangential Fourier transform. The left equation becomes
\[
        \partial_0\widehat h+\mathrm i\,\underline\xi\,\widehat h=0,
   \qquad \underline\xi=\sum_{j=1}^n \xi_j e_j,\qquad
                    (\mathrm i\,\underline\xi)^2=|\xi|^2 .
\]
We use the Fourier convention $\widehat{\partial_j h}=\mathrm i\xi_j\widehat h$ for $j>0$, with $\mathrm i$ the complex Fourier unit. The nontangential maximal function bounds the $L^2$ norms of all horizontal slices. On any compact annulus the equation splits under the projections
\[
 Q_\pm(\xi)=\tfrac12\big(1\pm\mathrm i\,\underline\xi/|\xi|\big)
\]
into multiplication by $e^{\mp x_0|\xi|}$. Uniform boundedness excludes the growing part, and dominated convergence on the vertical lines identifies the initial data in $L^2$ with the trace. Thus the Fourier transform of the trace lies in the range of $Q_+$ almost everywhere.

Cut off near zero and infinity, approximate in $L^2$ by smooth compactly supported functions on annuli, and apply $Q_+$. This preserves convergence by Plancherel and boundedness of $Q_+$. Symmetrizing in $\xi$ gives the conjugate symmetry required for real fields. Each approximant extends by the decaying exponential. Integration by parts in $\xi$ gives rapid tangential decay, uniformly up to the boundary, since powers of $x_0$ from differentiation are absorbed by exponential decay on the annulus. These fields have square integrable nontangential maximal functions and their inverse pullbacks to the ball stay bounded at the boundary pole. Away from that point the boundary values agree with the transformed traces. The right equation gives the same conclusions with $Q_+$ acting on the right. The boundary isometries therefore carry dense sets of traces into the respective Hardy spaces in both directions. Closedness gives the claimed identities \eqref{eq:conformal}.

\end{document}